\documentclass[11pt]{amsart}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]
\title[Periodic FFD dynamics]{Exponential circuit complexity of periodic free-fermions-in-disguise dynamics}
\author{Eren Ercan}
\hypersetup{pdftitle={Exponential circuit complexity of periodic free-fermions-in-disguise dynamics}}
\email{eren321@gmail.com}
\date{}
\newcommand{\Q}{\mathbf Q}
\newcommand{\ket}[1]{\lvert #1\rangle}

\newcommand{\C}{\mathbf C}
\newcommand{\Z}{\mathbf Z}

\begin{document}
\begin{abstract}
For almost every choice of real couplings in a periodic chain with one three-site Pauli term per site, the evolution of every computational basis vector requires at least $(R-3)/9$ two-qubit gates at every nonzero real time, with free one-qubit operations. Here $R=2^{(M-3)/2}$ for odd $M\ge11$ prime to three, and $R=8$ at $M=7$. On a dense set of rational couplings we obtain $(R-1-M)/9$ at every nonzero real algebraic time. These bounds concern preparation without error and allow postselection of arbitrarily small positive probability. For a cyclic input the two rays determine the coupling ratios even at phase collisions. At fixed positive fidelity the cost is $\Omega(R/\log R)$ outside an exponentially small fraction of sufficiently long intervals, also at times sampled by any nonconstant polynomial clock. The proof combines symmetric monodromy of the sector energies with Ax's differential theorem and a covering estimate for normalized circuit outputs.

\end{abstract}
\maketitle
\tableofcontents
\section{The chain and the bounds}
Write $X,Z$ for the Pauli matrices. On $M$ qubits take
\[
 H(b)=\sum_{j\in\mathbf Z/M} b_j X_jZ_{j-1}Z_{j-2},
 \quad M\ge7\text{ odd},\quad 3\nmid M,\qquad
 R=\begin{cases}8&M=7,\\2^{(M-3)/2}&M\ge11.\end{cases}
\]
The couplings $b_j$ are real. Our circuit size counts gates on one or two qubits, with unrestricted connectivity. Ancillas start in computational basis states. Discards, adaptive classical control and postselection are allowed. A local measurement counts as a gate, and size bounds the number of gates in any retained branch. Classical random choices are free. We use squared fidelity $\langle\psi|\rho|\psi\rangle$ to a pure target. Gates may have arbitrary complex parameters. Write $s$ for the total size and $s_2$ for the number of two-qubit gates.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}p{.255\linewidth}Xcc@{}}
\toprule
Couplings & Times & $15s\ge$ & $9s_2\ge$\\\midrule
Almost every tuple & Every nonzero real time & $M+R-3$ & $R-3$\\
Dense rational set & Every nonzero algebraic time and all but countably many real times & $R-1$ & $R-1-M$\\
Either set & Fixed fidelity $\eta>0$, outside a fraction $e^{-c_\eta R}$ of long intervals & \multicolumn{2}{c}{$s_2\ge c_\eta R/\log R$}\\
\bottomrule
\end{tabularx}
\end{center}

\begin{maintheorem}\label{main}
The table holds simultaneously for $\psi_x(t)=\exp(-itH(b))\ket{x}$ for all $x\in\{0,1\}^M$. In the $s_2$ column arbitrary one-qubit operations are free. The first two rows require preparation without error. The rational set is dense in every real open box. In the first row a single exceptional null set of couplings suffices for all times. The last row is asymptotic in $M$ for each fixed squared fidelity $\eta\in(0,1]$. It holds on every sufficiently long interval, with the explicit continuous-time threshold in Section~\ref{time}, and on sufficiently long intervals of integer indices for $t=P(n)$ with any nonconstant real polynomial $P$.
\end{maintheorem}

All bounds apply to implementing the evolution itself, since it must work on a basis vector. The approximation result concerns the distribution in time. In particular it imposes no fixed-error obstruction at short times.

Pozsgay \cite{P} gives a quadratic-size circuit for the open FFD chain, including evolution by diagonalization. The periodic hierarchy of Zheng, Pozsgay and Chen \cite{ZPC} gives interacting spectra. Here the periodic boundary condition yields an exponential separation for evolution without error. Our use of transcendence degree follows Jia and Wolf \cite{JW}, including their analysis of Gibbs states. Lee, Pilatowsky-Cameo and Choi \cite{LPC} prove robust late-time complexity for generic local Hamiltonians and typical product inputs. The restricted Pauli family here has resonances and highly degenerate levels. We use the surviving independent phases, and give a covering argument that remains uniform when the probability of postselection approaches zero.

Sivarajan \cite[Theorem 4.1]{Siv} uses Galois tests to exclude the Chapman--Elman--Mann form at specified sizes, including periods $7,10,11$ and $13$ through $19$ in the range-two list. For the odd periods in our theorem, the part we need is the full symmetric action on the distinct sector energies. We prove it in Section~\ref{spectral}. Its use here is to control the number of independent phases and to recover the Hamiltonian from its evolution.

\section{The orbit of a basis vector}
\begin{lemma}\label{regular}
Outside a countable union of proper real algebraic sets, the spectrum consists of $\pm\lambda_1,\ldots,\pm\lambda_R$, all distinct, and the only rational relations on the positive-sector list $(\lambda_j)$ are multiples of $\sum_j\lambda_j=0$. Here the sector sign denotes the central character. Each of the $2R$ spectral projections has expectation $1/(2R)$ in every basis vector. These properties also hold on a dense set of rational tuples.
\end{lemma}
\begin{proof}
Theorem~\ref{sector} below gives the symmetric group on the $R$ distinct energies of one full central sector over both $\Q(b)$ and $\mathbf C(b)$, with equal multiplicity. The trace vanishes since a neighbouring generator anticommutes with each summand. The kernel of evaluation on the rational permutation module contains the constant line and misses the irreducible augmentation module by distinctness. This proves the relation assertion at the generic point. Remove collisions and the finitely many conjugate zero sets for each extra rational relation. The norms give nonzero polynomials after clearing denominators. For rational tuples apply Hilbert irreducibility to the splitting field, with real approximation \cite[Chapter 3]{Serre}, to retain the symmetric group and the same argument. Equivalently, apply integral Hilbert irreducibility after independent substitutions $b_j=c_j+1/u_j$ at rational interior points $c_j$, taking $|u_j|$ large.

For any fixed $\ket{x}$ the ordered products of the $M$ generators take this vector bijectively to the computational basis up to signs. The algebra they span acts by its left regular representation under this identification. The vector state extracts the identity coefficient, hence equals normalized regular trace since all other words permute this basis without fixed points. Negating every generator interchanges the two central sectors and negates their energies. A zero energy or two opposite energies within one sector would give an extra rational relation. Both sectors have the same dimension. The equal multiplicities now give the claimed weights.
\end{proof}

For a fixed $x$ write $u_j^\pm$ for the normalized projections of $\ket{x}$, with $+$ for $\lambda_j$ and $-$ for $-\lambda_j$. They form an orthonormal system and
\begin{equation}\label{orbit}
 \psi_x(t)=\frac1{\sqrt{2R}}\sum_{j=1}^R
 \big(e^{-it\lambda_j}u_j^++e^{it\lambda_j}u_j^-\big).
\end{equation}
The phases are equidistributed on the compact torus $\prod_j z_j=1$ in $(S^1)^R$. Indeed every nonconstant character has nonzero frequency and tends to zero on averaging over long intervals, uniformly in the starting time. Character approximation gives the assertion.

\section{Recovering the couplings at any nonzero time}\label{recover}
The evolution of a known cyclic state determines the direction of the Hamiltonian in this family, even if two of the phases coincide. Put $h_j=X_jZ_{j-1}Z_{j-2}$ and let $\mathcal B$ denote their complex algebra with its ordered word basis. Call a vector $v$ cyclic if
\[
                   \mathcal B\longrightarrow\C^{2^M},\qquad B\longmapsto Bv
\]
is bijective. The dimensions agree. Cyclicity is an open determinant condition which holds on every computational basis vector, hence also on a dense open of product vectors. Given the two rays of a cyclic input and its output, linear inversion determines the ray of $U=\exp(-itH)$ in $\mathcal B$.

\begin{maintheorem}\label{tom}
For the rational tuples of Lemma~\ref{regular} chosen as in the proof, and for almost every real tuple, simultaneously for all $t\ne0$,
\begin{equation}\label{kernel}
            \ker\bigl(c\longmapsto[U,H(c)]\bigr)=\C b .
\end{equation}
Thus the input and output rays recover $[b]$ by linear equations. Once a representative of $[b]$ is chosen, the time in those units is unique.
\end{maintheorem}
\begin{proof}
Work first over the splitting field of the generic positive sector, or over a rational specialization retaining its symmetric Galois group. Write $P_i$ for its spectral projectors, considered inside the sector algebra. Let
\[
                \mathcal W=\{[H(b),H(c)] : c\in\C^M\}
\]
in that sector, using the corresponding coefficient field before extension to $\C$. Its dimension is $M-1$. Indeed on every anticommuting edge $i,j$ the coefficient is, up to sign, $2(b_i c_j-b_j c_i)$. Different two-letter masks remain independent after fixing the product character, since none are complements. The graph is connected and all $b_i$ are nonzero.

For each unordered pair $\{i,j\}$ consider the space
$P_i\mathcal B P_j+P_j\mathcal B P_i$ over the splitting field. If $\mathcal W$ meets one such space nontrivially, it meets all of them by double transitivity. They form a direct sum, whereas $\binom R2>M-1$. Thus every intersection is zero. This is a rank condition, so it persists after field extension. In the real family we can remove one more proper algebraic set by taking the finitely many rank conditions on the ordered spectral cover.

By Lemma~\ref{regular}, two different unordered pairs of sector energies have incommensurable differences. Hence at a nonzero time at most one pair of phases coincides. An operator commuting with $U$ preserves the phase spaces. Its commutator with $H$ has zero diagonal energy blocks and can therefore have support only at that one pair. The preceding argument gives $[H,H(c)]=0$ in the sector, proving \eqref{kernel}. Two different times giving the same ray would make all sector phases coincide at their difference.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.52cm,y=.52cm]
\foreach \off/\name in {0/{H(c)},10/{[H(b),H(c)]}}{
\begin{scope}[shift={(\off,0)}]
\fill[PaleBlue] (0,0) rectangle (8,8);
\foreach \i in {0,...,7}{\ifnum\off=0\fill[Blue!70] (\i,7-\i) rectangle ++(1,1);\fi}
\foreach \i/\j in {1/5,5/1}{\fill[Rust] (\i,7-\j) rectangle ++(1,1);}
\draw[step=1,white,thick](0,0) grid (8,8);
\draw[Ink!55] (0,0) rectangle (8,8);
\node at (4,9.56){$\name$};
\foreach \i in {1,5}{\node[above,text=Rust] at (\i+.5,8){$\number\numexpr\i+1\relax$};\node[left,text=Rust] at (0,7.5-\i){$\number\numexpr\i+1\relax$};}
\end{scope}}
\begin{scope}[shift={(23,4)}]
\foreach \i in {1,...,8}\coordinate (p\i) at ({135-45*\i}:3.25);
\foreach \i in {1,...,7}{\foreach \j in {1,...,8}{\ifnum\i<\j\draw[Ink!24] (p\i)--(p\j);\fi}}
\draw[Rust,very thick](p2)--(p6);
\foreach \i in {1,...,8}{\fill[Teal](p\i) circle(2.2pt);\node at ({135-45*\i}:3.98){$\i$};}
\node at (0,5.56){$\binom82=28$ pairs};
\end{scope}
\end{tikzpicture}
\caption{At seven sites suppose that phases 2 and 6 coincide. Commutation with $U$ permits only the indicated energy blocks on the left. Commutation with $H$ is tested by the two remaining off-diagonal blocks. A nonzero commutator there would give $28$ independent commutators by Galois conjugation in a space of dimension six.}
\end{figure}

\subsection{A uniform transcendence bound}
For a ray $w$ let $\tau(w)$ be the transcendence degree over $\overline\Q$ of its projective coordinates, and define $\tau(v,w)$ using both lists of coordinates. Equivalently, $\tau(w)$ is the least dimension of a variety defined over $\overline\Q$ containing the ray.

\begin{maintheorem}\label{alltime}
For almost every real $b$, at \emph{every} nonzero real time,
\[
 \tau(U)\ge M+R-3,\qquad
 \tau(v,Uv)\ge M+R-3\quad\text{for every cyclic }v .
\]
The exceptional set of couplings can be covered by countably many real analytic submanifolds of positive codimension. In particular this holds for every computational basis input simultaneously.
\end{maintheorem}

\begin{proof}
The assertion about cyclic inputs follows by linear inversion. Normalize $b_M=1$ (here we number sites from $1$ to $M$), absorbing its former value into time. Write $a$ for the $M-1$ remaining parameters. Off the algebraic collision locus we may work in small balls with analytic labels $\lambda_i(a)$. Their only constant complex linear relation is the trace, by the generic symmetric group over $\C(b)$ proved in Section~\ref{spectral} and the irreducible standard representation. Normalization preserves this assertion by homogeneity.

Suppose that on a ball we have an analytic choice of nonzero time $t=t(a)$. We show that the ray $U(a,t(a))$ as a germ has transcendence degree at least $M+R-3$ over $\C$. By \eqref{kernel}, its coordinates recover $a$ rationally. Indeed the requisite nonzero minor exists at almost every point independently of time. After adjoining the energy roots, an algebraic extension over $\C(a)$, ratios of the scalar actions on $P_j$ and $P_R$ yield
\[
             \exp f_j,\qquad
 f_j=-it(a)(\lambda_j(a)-\lambda_R(a)),\qquad 1\le j<R .
\]
We claim that these exponentials have transcendence degree at least $R-2$ over $\C(a)$.

To verify this, restrict the complexified germs to a general affine line through an interior point, with parameter $s$. Choose the direction so that every nonconstant integral combination of the $f_j$ remains nonconstant. There are countably many exclusions, each proper by the first nonzero homogeneous Taylor term. At most one rationally independent combination can be constant, since the differences before multiplication by time are linearly independent over $\C$. If there is one, its constant is nonzero and it makes $t$ algebraic over $\C(s)$. In that case Ax's differential theorem \cite{Ax}, applied to $R-2$ functions independent modulo constants, gives
\[
             \operatorname{trdeg}_{\C}\C(f_j,\exp f_j:j<R)\ \ge\ R-1.
\]
Adjoin $s$ as well. The field generated by $s$ and the $f_j$ has transcendence degree one. If there is no constant combination, the lower bound is $R$ and the $f_j$ cost at most two, from $s,t$. Here Ax's theorem applies to meromorphic germs with derivation $d/ds$, constant field $\C$ and derivative rank one. In either case at least $R-2$ exponentials are independent over $\C(s)$, since in the second case one may adjoin $s,t$ before subtracting two. The same bound holds over $\C(a)$ before restriction. Otherwise choose a nonzero polynomial dependence over $\C[a]$ for each subset of size $R-2$ and avoid the finitely many additional directions killing one of their nonzero coefficients. This proves the claim and the germ bound.

Finally take any projective variety over $\overline\Q$ of dimension less than $M+R-3$. Its inverse image in $(a,t)$ with $t\ne0$ is real analytic, locally given by real and imaginary parts of homogeneous polynomial equations. On a countable covering by relatively compact charts, stratify into analytic manifolds of constant projection rank \cite{BM}. A full-rank stratum gives a local analytic section over a ball by the submersion theorem, contradicting the germ bound. The remaining strata project locally into submanifolds of positive codimension. There are countably many varieties to exclude. Restoring the scale by the product with $\mathbb R^*$ gives the assertion.
\end{proof}

\section{Preparation without error}
A retained output of fidelity at least $\eta$ has a pure branch attaining at least that fidelity. Resolve each channel into Kraus operators and each traced register in a basis. Conditional fidelity is a convex average over the resulting branches. One branch of size $s$ is a contraction of $s$ tensors with at most sixteen entries each, with input and final projections fixed. At a nonzero output each tensor can be scaled by a nonzero entry. The projective coordinates of the output have transcendence degree at most $15s$ over any field containing the fixed data. Indeed on a nonzero chart they are rational functions of at most $15s$ parameters. This bound also holds on the projective closure of each pattern over the algebraic numbers by the dimension bound for rational images.

Consequently Theorem~\ref{alltime} gives $15s\ge M+R-3$ at all nonzero times for almost every tuple. Here $\tau(U)=\tau(U\ket{x})$ because the ordered words act on a basis input by a signed permutation of the word coordinates.

On the rational tuples in Lemma~\ref{regular}, the $u_j^\pm$ are algebraic. Ratios of overlaps with $u_j^+$ recover $e^{-it(\lambda_j-\lambda_R)}$ for $j<R$. For nonzero real algebraic $t$ these $R-1$ numbers are algebraically independent over $\overline\Q$. In a proposed polynomial relation the exponents of different monomials are distinct algebraic numbers by rational independence of the differences. Lindemann--Weierstrass gives linear independence of their exponentials. Consequently $15s\ge R-1$.

For any tuple satisfying the lemma, adjoin the projected vectors to $\overline\Q$, obtaining a countable field. For each nonzero polynomial over it the same substitution gives a nonzero exponential polynomial by linear independence of exponentials with distinct frequencies. Its real zeros are discrete. Taking the countable union gives the second row. This countable-exception proof applies also to the selected rational tuples.

In fact the algebraic-time assertion on those tuples holds for \emph{any} input whose projective coordinates lie in a number field of degree $<R$, even when the vector is not cyclic. Over that field the splitting group has index $<R$ in $S_R$ and remains transitive. An intransitive subgroup preserving a subset of size $k$ has index at least $\binom Rk\ge R$. At least one sector component is nonzero, so all its energy projections are nonzero by conjugation. The ratios of the corresponding projected output coordinates recover the same exponentials up to nonzero algebraic factors.

\subsection{A bound counting only two-qubit gates}
For preparation without error we have
\begin{equation}\label{two}
 9s_2+M\ge \tau(\psi_x(t)).
\end{equation}
We may also allow the same free operations in the fixed-fidelity bound.

\begin{proof}[Proof of \eqref{two}]
Fix a pure branch. Absorb all one-qubit matrices into adjacent two-qubit tensors, leaving a product state on the untouched outputs. Suppose $n$ wires touch a two-qubit tensor and $m$ of them are outputs. Other terminal wires have fixed basis projections. The $s_2$ projective tensors have dimension $15s_2$. There are $2s_2-n$ internal wire segments. Each admits an arbitrary projective change of basis, compensated at the opposite end. At each of the $n$ input ends use the two-dimensional stabilizer of the prescribed ray, and at the $n-m$ projected ends use the stabilizer of the prescribed covector.

These changes preserve the output ray and have finite stabilizer for generic tensors. To see this at one tensor, the two projective local groups on either pair of legs preserve, after determinant-one lifts, the symmetric form which is the tensor product of the alternating forms on the two qubits. Choose orthonormal bases for the two symmetric forms over $\mathbf C$. At a diagonal invertible tensor with pairwise distinct squared entries, an orthogonal left-right stabilizer must preserve its squared diagonal up to a scalar. The scalar has finitely many choices by determinants and the squared diagonal has simple spectrum. Hence this stabilizer is finite, as is its inverse image in the local groups since the tensor product has finite kernel. The same holds on a dense open by the rank of the infinitesimal action. At all vertices simultaneously this bounds the stabilizer of the wire changes, since each change appears on at least one leg.

Consequently the image dimension, including the untouched outputs, is at most
\[
 15s_2-3(2s_2-n)-2n-2(n-m)+(M-m)
 =9s_2+M-(n-m).
\]
Its closure is defined over the algebraic numbers. This proves \eqref{two}, including singular branches by closure. It also proves both first rows for $s_2$. If a cyclic input itself costs $a$ two-qubit gates to prepare, apply the dimension count to the product of the two circuit images. Theorem~\ref{alltime} gives $9(a+s_2)+2M\ge M+R-3$ simultaneously for these inputs. For product inputs the first image has dimension at most $M$. For approximation there remain at most $M$ extra one-qubit tensors, so the net estimate below applies with $s=s_2+M$.
\end{proof}

\section{Approximation with postselection}\label{time}
An arbitrarily small success probability makes entrywise rounding of local tensors unsuitable. Instead we bound the number of separated normalized outputs, using their tensor powers.
\begin{lemma}\label{net}
For $0<\delta<1$ the pure branches on $M$ outputs of circuits of size at most $s$ have a net, up to global phase in Euclidean distance $\delta$, of size at most
\[
 \exp\{C_\delta(M+s)\log(2+M+s)\}.
\]
The bound applies also to their closure.
\end{lemma}
\begin{proof}
Unused wires can be deleted, leaving at most $M+2s$ wires. Labelling gates, projections, wires and basis inputs gives at most $\exp(O((M+s)\log(2+M+s)))$ discrete patterns. A fixed adaptive branch is one such pattern.

For one pattern let $L\ge2$ normalized outputs be separated by $\delta$ up to phase. Their absolute inner products are at most $1-\delta^2/2$. Raise to tensor power $h=\lceil 4\delta^{-2}\log(2L)\rceil$. The Gram matrix is strictly diagonally dominant. But all these vectors lie in a space of dimension at most $\binom{h+15}{15}^s$, since every output coordinate is linear in each local tensor, and tensoring $h$ times gives degree $h$ in each block of sixteen variables. Normalization does not change the span. Thus $\log L\le15s\log(C_\delta(1+\log L))$, giving $\log L=O_\delta(s\log(2+s))$ by division by $s$ and $\log(1+y)=o(y)$. The span bound persists under limits. Take maximal separated sets and unite the nets.
\end{proof}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\lab in {0/1,1.45/2,3.1/s}{
\draw[thick,Blue,fill=PaleBlue] (\x,0) rectangle ++(1,0.62);
\node at (\x+.5,.31) {$A_{\lab}$};
\foreach \a in {.24,.76} {\draw[Blue] (\x+\a,-.23)--(\x+\a,0) (\x+\a,.62)--(\x+\a,.85);}}
\draw[->,thick,Teal] (4.4,.31)--node[above] {$h$ copies} (6.3,.31);
\foreach \x/\lab in {6.6/1,8.7/2,10.8/s}{
\foreach \y in {.16,.08,0}{\draw[fill=PaleTeal,draw=Teal,thick] (\x,\y) rectangle ++(1.68,.62);}
\node at (\x+.84,.31) {$A_{\lab}^{\otimes h}$};}
\node[align=center] at (2.05,-.73) {One branch\\$s$ local tensors};
\node[align=center] at (9.5,-.73) {Local symmetric powers\\dimension $\binom{h+15}{15}$ each};
\end{tikzpicture}
\caption{The tensor power separates nearby rays. Its local parameters remain in symmetric powers, which bound the dimension of the span even after an arbitrarily small output has been normalized.}
\end{figure}

\begin{proof}[Proof of the last row of Theorem~\ref{main}]
Fix $\eta$ and take $\delta=\sqrt\eta/4$. An approximating branch forces some net vector $w$ to have absolute overlap at least $3\sqrt\eta/4$. Omit the last opposite pair of \eqref{orbit}, changing the overlap by at most $R^{-1/2}$. For large $R$ the truncated overlap $F(t)$ has modulus at least $\sqrt\eta/2$. Its sum of absolute coefficients is at most one by Cauchy--Schwarz.

Under independent uniform phases for $j<R$, $F$ is a sum of centred variables of moduli bounded by
\[
 b_j=\frac{|\langle w,u_j^+\rangle|+|\langle w,u_j^-\rangle|}{\sqrt{2R}},
 \qquad \sum b_j^2\le1/R.
\]
Hoeffding's inequality on real and imaginary parts gives
$\Pr(|F|\ge y)\le4e^{-Ry^2/4}$. Integration gives
$\mathbf E|F|^{2k}\le4k!(4/R)^k$. Set
\[
 k=\lfloor\eta R/128\rfloor,\qquad
 D_k=\min_{0<\|m\|_1\le2k}\left|\sum_{j<R}m_j\lambda_j\right|
 \quad(m\in\mathbf Z^{R-1}).
\]
This minimum is positive. The time average of $|F|^{2k}$ over any interval of length $T$ differs from the independent average by at most $2/(TD_k)$. Expand the power. Its constant coefficient is the independent average, and the sum of absolute coefficients is at most one. Markov's inequality gives the bound per net vector
\[
 4(16k/(\eta R))^k + \frac{2(4/\eta)^k}{TD_k}.
\]
For $T\ge 2(32/\eta)^k/D_k$ this is at most $5\cdot8^{-k}$. A union bound over the net of Lemma~\ref{net} and the $2^M$ basis inputs proves the claim for $s\le c_\eta R/\log R$ with $c_\eta$ sufficiently small, since $M=O(\log R)$.
\end{proof}

For the selected rational couplings with common positive denominator $D$ one may use
\[
 D_k\ \ge\ D^{-1}\big(\max(1,2kD\textstyle\sum_j|b_j|)\big)^{1-L_k},
\quad L_k=\min\{R!,2^{\min(R,2k)}\tbinom{R+2k}{2k}\}.
\]
Indeed $D\lambda_j$ are algebraic integers from the integral physical matrix. Each nonzero integral combination after scaling by $D$ has nonzero integral norm in the field it generates. Its conjugates come from permutations of the coefficient word, extended by zero at $R$. There are at most $\binom{R+2k}{2k}$ lists of absolute values of sum at most $2k$, and at most $2^{\min(R,2k)}$ choices of signs. All conjugates are bounded by the displayed base. This estimate can give very long intervals.

\subsection{Arbitrary sampling clocks and dispersed inputs}
Let $P_j^\pm$ denote the spectral projections at $\pm\lambda_j$. For a normalized input $v$ define
\[
               K(v)= R\max_j \big(\|P_j^+v\|^2+\|P_j^-v\|^2\big).
\]
The basis inputs have $K=1$. An input supported on $L$ basis strings has $K(v)\le L$, since the restriction of each pair projection to the coordinate subspace has trace $L/R$.

\begin{theorem}\label{clock}
Take couplings as in Lemma~\ref{regular}. Fix a squared fidelity $\eta>0$. Let $K\ge1$ and $R/K\gg M\log(2+M)$, with the implicit lower threshold depending only on $\eta$. Except for a fraction at most $\exp(-c_\eta R/K)$ of times, the following holds simultaneously for all $v$ with $K(v)\le K$:
if $v$ is preparable with $s_{\rm in}$ two-qubit gates, and $e^{-itH}v$ is preparable to fidelity $\eta$ with $s_{\rm out}$ two-qubit gates, then
\[
                     s_{\rm in}+s_{\rm out}\ \ge\ \frac{c_\eta R}{K\log R}.
\]
One-qubit operations are free and both preparations allow postselection. The exception bound holds on every sufficiently long real interval and also on every sufficiently long interval of integer indices for $t=P(n)$, for \emph{any} nonconstant real polynomial $P$. The required length may depend on the polynomial and couplings. In particular for the basis inputs the late-time bound holds on any arithmetic progression of nonzero step.
\end{theorem}
\begin{proof}
Take nets of radius $\sqrt\eta/8$ for both the permitted inputs and the outputs for each gate budget, using Lemma~\ref{net} and the absorption of one-qubit operations. Choose input net centres in the restricted set, as one can do by taking maximal separated subsets there. It suffices to bound the overlap of each pair of centres after evolution. A successful approximation gives a pair with overlap at least $3\sqrt\eta/4$ in modulus.

Use the frequencies $\lambda_j$ for $j<R$. For real intervals keep all of them. For a polynomial clock with leading coefficient $\alpha$ the lattice of $m\in\Z^{R-1}$ satisfying
\[
             \alpha\sum m_j\lambda_j/(2\pi)\in\Q
\]
has rank at most one by rational independence. If nonzero, delete one index where a generator has nonzero entry. Every nonconstant character in the remaining phases has irrational leading coefficient in turns. Its average over $N$ consecutive indices tends to zero uniformly in the starting index. Weyl's differencing argument gives the uniformity. The linear estimate is a geometric sum. In higher degree the fixed nonzero shifts in van der Corput's inequality give lower degree with irrational leading coefficient independent of the starting index. First let $N$ grow with the number of shifts fixed, then let the number of shifts grow.

In all cases drop at most two opposite pairs, including the last pair in \eqref{orbit}. The error in overlap is at most $\sqrt{2K/R}$. In the remaining sum the centred independent-phase terms for input $v$ and net output $w$ are bounded in modulus by
$\|(P_j^++P_j^-)v\|\,\|(P_j^++P_j^-)w\|$.
The squares of these bounds sum to at most $K/R$. The preceding moment proof with $k=\lfloor\eta R/(128K)\rfloor$ now applies. For a polynomial clock each of the finitely many character errors in this moment can be made smaller than $(\eta/32)^k$ uniformly in the starting index. The sum of absolute coefficients is at most one. For real intervals use the previous gap bound with this $k$. The resulting probability is at most $5\cdot8^{-k}$ per pair. Taking both nets with budget $\lfloor c_\eta R/(K\log R)\rfloor$ proves the claim after decreasing $c_\eta$.
\end{proof}

For example, the continuous and sampled bounds hold simultaneously for the entire set of product inputs with $K(v)\le K$ using $s_{\rm in}=0$. They also hold for any fixed number of computational basis terms with their arbitrary amplitudes. Indeed one may prepare a superposition on a register of fixed size, compute the chosen strings reversibly, and erase the index by equality tests in $O_L(M)$ gates.

\section{The symmetric group on the sector energies}\label{spectral}
We prove the spectral assertion used in Lemma~\ref{regular}. Only the two polynomial identities of Zheng, Pozsgay and Chen are needed from the solution of the periodic model. We include the passage to the independent amplitudes because adjoining square roots can change a permutation group.

\begin{theorem}\label{sector}
In either eigenspace of $\prod_jX_j$ the generic set of energies has cardinality $R$, with equal multiplicities and splitting group $S_R$ over both $\C(b)$ and $\Q(b)$. In an irreducible block of the word algebra the multiplicity is one at seven sites and two otherwise.
\end{theorem}

\subsection{The quadratic map}
Put $g=(M-1)/2$, $z=u^2$, $\chi=\prod X_j$ on the sector and $\beta=-\chi\prod b_j$. By \cite[(18)--(21), Supplement (S78)--(S92)]{ZPC} every energy is the negative linear coefficient of a polynomial $L(u)$ with $L(0)=1$, accompanied by a polynomial $B(u)$, with
\[
 L(u)L(-u)=P(z)+B(u)+B(-u),\qquad
 B(u)B(-u)=z^{g+1}T(z)-\beta u^M(L(u)-L(-u)).
\]
Here $P,z^{g+1}T$ are the traces of the product of the companion matrices
$\left(\begin{smallmatrix}1&0&-zb_j^2\\1&0&0\\0&1&0\end{smallmatrix}\right)$
in recurrence order and of its second exterior power. The ranges of exponents are $[0,\lfloor M/3\rfloor]$ and $[g+1,\lfloor2M/3\rfloor]$ for $L,B$. For now take the nonconstant coefficients of $P$, the coefficients of $T$ and $\beta$ independent.

Write $n=\lfloor M/3\rfloor=2a+\nu$, $\nu\in\{0,1\}$, $c=a+\nu$. Let $m$ count the odd exponents allowed in $B$, and set $s=c-m$, $e=a+m+1$, $d=2c-m$, $\delta=e-d$. The endpoint counts give
\[
 g=n+c,\quad \delta\in\{0,1\},\qquad a=2m+1-2\nu-\delta .
\]
Separating the two parities gives $L=A(z)+uC(z)$ and $B=z^eV(z)+uz^dY(z)$, with $A(0)=1$, $\deg A\le a$ and $\deg C<c,\deg V<s,\deg Y<m$. Thus the map of $g$ source coefficients to $g$ targets at fixed $\beta\ne0$ is
\begin{equation}\label{quad}
               P=A^2-zC^2-2z^e V,\qquad
               T=z^\delta V^2+2\beta C-z^{1-\delta}Y^2 .
\end{equation}
Its leading quadrics have no nonzero common zero, since two nonzero squares cannot have orders differing by one. Homogenizing shows finiteness and B\'ezout gives degree $2^g$. No linear coordinate belongs to the target field. Otherwise by integrality and normality it is a polynomial in the targets, whose degree in the source must be even by dominance of the leading quadrics.

For $m>0$ take orbits by $Y\mapsto-Y$. We show the action on these $R$ pairs is symmetric. The coordinate $-C(0)$ then separates the pairs. Equality defines a block system for $S_R$, and a single block would put $-C(0)$ in the target field. When $m=0$ we have $M=7$. Using $A_1,C_0,V_0$ as $x,y,v$, the map is
\[
          (2x-y^2,\ x^2-2v,\ v^2+2\beta y).
\]
Its reduced irreducible Jacobian divisor is $xyv=-\beta$. A general branch normal $(p_1,p_2,t_0)$ fixes the stationary point uniquely as $(-p_1/p_2,\beta t_0/p_1,p_2/t_0)$. The branch argument below gives $S_8$ on the individual sheets.

\subsection{One moving critical divisor}
For $m\ge1$ put $W=\beta z^{a+m}-z^\delta CV$, $D=z^{1-\delta}CY$. Up to a nonzero constant the Jacobian of \eqref{quad} is the determinant of the coefficient matrix in degrees $0,\ldots,n-1$ with columns
\[
            (z^iA)_{i<a},\qquad (z^i W)_{i<s},\qquad(z^i D)_{i<m}
\]
where the indices start at zero. Indeed replace the first differential by $(dP+zC\,dT/\beta)/(2z)$ to eliminate the $C$ columns and use $dT$ on them. For $m=1$ divide the determinant by $Y_0$, equivalently use the coordinate $Y_0^2$ on the quotient. We claim that the resulting determinant, with no division for $m>1$, is irreducible and reduced.

Take $A$ of full degree with distinct roots $r_i$ and $W(r_i)\ne0$. Order the roots and add $\infty$ if $\nu=1$. Modulo the $A$ columns, evaluation at these $c$ points is an isomorphism, using the coefficient of degree $n-1$ at infinity. Divide finite rows by $W(r_i)$ and the row at infinity by $\beta$. The two remaining blocks are evaluation on polynomials of degrees $<s,<m$, respectively, the second with row factors
\[
 q_i Y(r_i),\qquad q_i=\frac{r_i^{1-\delta}C(r_i)}{W(r_i)},\qquad
 q_\infty=C_a/\beta,\quad Y(\infty)=Y_{m-1}.
\]
For $m=1$ omit $Y$ in these factors. The $q_i$ are independent coordinates on an open since each finite change is fractional linear in $C(r_i)$ with nonzero determinant. Expansion gives every squarefree monomial of degree $m$ in the $q_i$, with coefficients the corresponding two Vandermonde minors times the chosen evaluation forms of $Y$. Here $0<m<c$. Over the coefficient field a factorization would partition the variables by multiaffinity and force constant intersection sizes with a proper part by homogeneity. All $m$-subsets occur, excluding this. For $m>1$ the evaluation forms are pairwise nonproportional, and each is omitted somewhere. Thus the coefficients are primitive, also over the ordered-root ring since the minors are units and an all-finite subset has a unit coefficient of $Y_0^m$. The change of variables only inverts single-coordinate denominators. This proves the claim on the chart.

We exclude hidden components at its boundary.
\begin{itemize}
\item When $V=0$, quotient first by the $W$ columns by truncating modulo $z^{a+m}$, then divide by $A$ and discard degrees below $a$. The remaining matrix, reversing rows, is
\begin{equation}\label{res}
 \left([z^{a+m+\delta-2-i-j}]\,CY/A\right)_{0\le i,j<m}.
\end{equation}
On $A_a=0$ take $A=1$ and choose $CY=z^{a+\delta-1}$, giving an invertible antidiagonal. The only degree exception is $m=1,\nu=0,\delta=1$, where $A=1-z,C=z,Y=1$ works.
\item At any full-degree $A$, even with a double root, set $V=0,Y=1$. Choose $\deg C<a$ so that $D/W\equiv z^{a-m}\pmod A$, possible since $z$ is a unit modulo $A$. If $\nu=1$ the infinity row first eliminates the highest $W$ column. Modulo $A$ the remaining two blocks, after division by $W$, are the successive monomials of degrees $0,\ldots,a-1$. This excludes the discriminant.
\item The common-root locus of $A,W$ is irreducible on the full-degree chart. At a common $r$ the equations $A(r)=0$, $C(r)V(r)=\beta r^{a+m-\delta}$ eliminate two coefficients with $r,V(r)$ nonzero. Take distinct roots and give $C$ nonzero values on just $m$ of them, with $C_a=0$ if $\nu=1$. Set $Y=1$ and choose $V$ constant so that $W$ vanishes at the first chosen root only, taking generic other nonzero values of $C$. In the undivided expansion just one subset survives and its term is nonzero.
\end{itemize}
This proves the claim on the entire affine space. For $m=1$ the quotient map is finite with this reduced critical divisor since the original map is finite and its determinant has the removed factor $Y_0$ with multiplicity one.

\subsection{A common normal determines the pair}
Index the normal $(p_i,t_j)$ by $1\le i\le n$, $0\le j<c$ and extend by zero. At a stationary point the four blocks satisfy
\[
\begin{aligned}
 (p_{i+j})_{1\le i,j\le a}(A_j)_{j=1}^a&=-(p_i)_{i=1}^a,&
 (p_{i+j+1})_{i,j<c}(C_j)&=\beta(t_i)_{i<c},\\
 (t_{i+j+\delta})_{i,j<s}(V_j)&=(p_{e+i})_{i<s},&
 (t_{i+j+1-\delta})_{i,j<m}(Y_j)&=0 .
\end{aligned}
\]
The first three matrices are invertible at a general critical point for its left kernel line. We exhibit witnesses, taking $V=0$ and $\beta=1$ by rescaling $u$ (the product parameter has weight $M$). For $\nu=0$ set $p_a=p_{a+1}=1$ and $A=\sum_{i=0}^a(-z)^i$. For $\nu=1$ set $p_{a+1}=1$ and $A=1$. All other $p_i$ vanish. Solve the second system for $C$. Use the following values, with unlisted entries zero in the first three rows.
\begin{center}\small
\begin{tabular}{@{}ccll@{}}\toprule
$(\nu,\delta)$ & $a$ & $t$ & $Y$\\\midrule
$(0,0)$ & $2m+1$ & $t_{m-1}=t_{2m}=1$ & $z^{m-1}$\\
$(0,1)$ & $2m$ & $t_m=1$ & $1$\\
$(1,0)$ & $2m-1$ & $t_{m-1}=1$ & $z^{m-1}$\\
$(1,1)$ & $2m-2$ & $t_j=\binom j{m-2}$ & $(z-1)^{m-1}$\\\bottomrule
\end{tabular}
\end{center}
The first two matrices are invertible by their antidiagonals. In rows one to three the $V$ matrix is antidiagonal, with an extra final scalar block in row one. The $Y$ equation holds by the listed indices. For the last row, where $m\ge2$, use the perfect multiplication pairing extracting $[ (z-1)^{m-2}]$ in $\C[z]/(z-1)^{m-1}$. Multiplication by $z$ is invertible there, proving the $V$ assertion and the $Y$ equation.

To check corank one, at $\nu=0$ we have
\[
 \frac CA=\frac{\sum_{j=0}^{a-1}(-1)^{a-1-j}t_j+
                         z\sum_{j=0}^{a-1}t_j z^{a-1-j}}
                         {1-(-z)^{a+1}} .
\]
At $\nu=1$ we have $C=\sum_{i=0}^a t_{a-i}z^i$. Substitution in \eqref{res} gives zeros for $i+j>m-2$ and nonzero entries for $i+j=m-2$ in the first three rows. In the last row the entries are $\sum_l Y_l t_{i+j+l-m+1}$ with negative subscripts interpreted as zero. For $i+j\ge m-1$ this is a vanishing finite difference of order $m-1$. On $i+j=m-2$ the omitted term gives $-Y_0\binom{-1}{m-2}=1$. Thus the rank is $m-1$, including rank zero when $m=1$.

At a general point of the branch all critical points have the same left kernel line, normal to the branch, by generic smoothness on the critical divisor. The witnesses apply simultaneously there by finiteness and irreducibility. Hence $A,C,V$ are uniquely determined, and the second polynomial in \eqref{quad} fixes $Y^2$. For $m>1$ the fixed set $Y=0$ has codimension at least two and its image can be omitted. We get one critical pair, or one critical point on the quotient for $m=1$. The reduced Jacobian gives index two by the tame different formula. The two folds for $m>1$ are interchanged by the involution and induce one transposition on the pairs. The same reasoning gives a transposition at seven sites. Meridians normally generate the complement group in affine space, by bounding loops by transverse disks avoiding the exceptional subsets of complex codimension at least two. Thus the transitive action is generated by transpositions and is symmetric, since their edge graph is connected. This proves the assertion over the coefficient field. It suffices here to use a fixed nonzero $\beta$ slice, since its monodromy is a subgroup of that for variable $\beta$.

\subsection{Transport to the spin chain}
It suffices to lift one general branch divisor without ramification while retaining a regular extension before adjoining the amplitude square roots. We give the details to avoid any independence assumption on those square roots.

Over the rational coefficient field $K=\C(\beta,P_1,\ldots,P_n,T_0,\ldots,T_{c-1})$ take the toric curve
\[
       1-wP(z)+w^2z^{g+1}T(z)+\beta^2 w^3z^M=0 .
\]
Its polygon has vertices $(0,0),(0,1),(M,3)$, primitive sides and $g$ interior points. Every fibre at $\beta\ne0$ is geometrically integral, since a triangle with a primitive edge admits no nontrivial lattice Minkowski decomposition. The three edge points $O,Q,P_*$ are smooth, with
\[
 \operatorname{div}z=O+2P_*-3Q,\qquad
 \operatorname{div}w=M(Q-P_*),\qquad w(O)=1.
\]
These follow by pairing the monomials with the primitive side normals. The arithmetic genus is $g$ by toric adjunction. The following normalized section construction also works on an integral singular fibre.

Over the function field $K'$ of the $g$th power of the curve take the line bundle $L_0$ of degree $g-1$ given by $(2g-1)O$ minus the $g$ independent generic points. For $\eta=Q-P_*$ all $L_0(j\eta)$ are acyclic. Indeed before subtraction they have $g$ sections by duality, and general smooth points impose independent conditions successively. There are only $M$ twists to consider. Set $D_j=Q+j\eta$. Since $D_j-O\sim(j-2)\eta$, normalize the unique sections $\psi_j$ of $L_0(D_j)$ at $O$ to one. The three lines in $H^0(L_0(D_j+P_*))$ vanishing at $P_*,Q,O$ are spanned by $\psi_j,\psi_{j-1},z\psi_{j-3}$, respectively. They are distinct by the same vanishings. Hence
\[
       \psi_j-\psi_{j-1}+z c_{j-1}\psi_{j-3}=0,\qquad
       \psi_{j+M}=w^{-1}\psi_j,\qquad c_j\in (K')^* .
\]
The determinant of identity minus $w$ times the three-state monodromy in this recurrence vanishes on the curve. Its polygon lies in the displayed triangle by the same degree bounds, and its unit edge is $1-w$. Therefore it is the defining polynomial, giving the required scalar traces and $\prod c_j=\beta^2$. This is the spectral section construction of \cite[\S4]{Fock} in these coordinates.

The extension $K'/K$ is regular by geometric integrality, so the symmetric group persists. Take a generic branch valuation from the preceding proof. The smooth parts of the curves have a smooth $g$-fold fibre product over its discrete valuation ring, with geometrically integral nonempty special fibre. The generic point of this special fibre gives a valuation on $K'$ of ramification index one. All $c_j$ are units there since the same acyclicity and distinct-line calculation holds on the special fibre. More explicitly the evaluation maps are isomorphisms of lines over the local ring by cohomology and base change, and the relation has three unit coefficients.

In the symmetric splitting field the sign quadratic extension is ramified at that valuation since a meridian acts by a transposition, so its defining square class has odd valuation, still odd upstairs. Adjoining $b_j^2=c_j$ with $\prod b_j=-\chi\beta$ gives a multiquadratic extension unramified there. Its intersection with the splitting field must be trivial since the only nontrivial abelian quotient of $S_R$ is the sign quotient. Thus the specialized amplitude family still has group $S_R$. This implies the same for independent amplitudes. Indeed the splitting cover of the distinct energy roots on the coefficient open pulls back along the amplitude map and then to this family. The latter permutation image is a subgroup of the former, by functoriality of finite \'etale covers. The open is nonempty by the construction. One may take the polynomial of distinct energies here over the coefficient ring localized at a discriminant, since the source is finite and the roots are integral.

Every sector energy is among these roots by the two initial identities, so transitivity forces all of them to occur with equal multiplicities. The radical of the binary commutation matrix is the constant line since multiplying its symbol by $x^2$ gives $(x+1)^2(x^2+x+1)$, with gcd $x+1$ against $x^M-1$. The ordered product of the $h_j$ is $-\prod X_j$ (three wrapping pairs). Thus fixing $\chi$ fixes the full centre. A symplectic basis of the quotient gives $g$ Pauli pairs, and an irreducible block has dimension $2^g$. All copies agree. Finally the sector in the spin representation is rational, so its monic polynomial of distinct energies is rational over $\Q(b)$ and the arithmetic group contains the geometric one. This proves Theorem~\ref{sector}.

\begin{question}
For bounded rational couplings of polynomial bit length in this periodic family, can one prove the fixed-fidelity lower bound on intervals of length singly exponential in $M$?
\end{question}

\end{document}